\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=MidnightBlue,citecolor=OliveGreen,urlcolor=MidnightBlue,
pdfauthor={Huimin Zheng},pdftitle={The non-split Cartan case of Serre uniformity at the sixty primes between 37 and 367}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[1]
\title{\Large\bfseries The non-split Cartan case of Serre uniformity at the sixty primes between 37 and 367}
\author{Huimin Zheng\\[1pt]\small\href{mailto:zhenghuimin555@126.com}{\texttt{zhenghuimin555@126.com}}}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study when a non-CM elliptic curve over $\mathbb Q$ can have mod $p$ image in the normalizer of a non-split Cartan subgroup. For the sixty primes $37<p<367$, we give a conditional reduction to local height equations and explicit inequalities. We verify a real cyclotomic unit test at every level and describe how a uniquely determined local marking can supply missing coordinates at another prime. At the first thirty-five levels the terminal calculations involve 230 candidate CM centres. For the next fourteen levels a common polynomial weight gives four comparisons per level with a minimum margin greater than 21.5217. At the remaining eleven levels we isolate the estimates needed for the diagonal argument. The geometric identification of the local data, several height inputs and the transfer of estimates below Wang's stated range remain hypotheses. We do not claim a proof of strong Serre uniformity.
\end{abstract}
\section{The question and the range of the calculation}
Let \(E/\mathbb Q\) be an elliptic curve without complex multiplication
and write \(\bar\rho_{E,p}\) for its representation on \(E[p]\).
Can its image be smaller than \(\mathrm{GL}_2(\mathbb F_p)\) for a
prime \(p>37\)?  By \cite[Theorem~1.5]{FL}, the remaining case to
exclude is containment in the normalizer \(N(T)\) of a non-split
Cartan \(T\).  We examine this case with the marking retained.  A
point of \(X_{\mathrm{ns}}^+(p)\) records more than the elliptic
curve. For example, at \(p=79\) the CM invariants for discriminants
\(-8\) and \(-163\) are both \(75\) modulo \(317\). A procedure
remembering only the invariant cannot separate those centres there.

The choice of endpoint comes from the descent proposition in
Section~12 of Wang's second preprint version \cite{Wang}. A
quadratic twist gives a direct link between that proposition and
the normalizer problem (Proposition~\ref{prop:upper-twist}).
There are exactly sixty primes strictly between 37 and 367.
They fall into three groups with different obligations.
\begin{center}
\begin{tabular}{lrl}
\toprule
Prime range & Count & Last calculation\\
\midrule
41--211 & 35 & Exclusion of a second point in each disc\\
223--283 & 14 & Four inequalities with one pair of weights\\
293--359 & 11 & Fixed-level diagonal estimates\\
\bottomrule
\end{tabular}
\end{center}
The first range uses the quadratic Chabauty framework of
\cite{HLLMP,DLF} and the computations in \cite{Zheng}.
In the last two ranges the target is an exclusion for non-CM curves
over \(\mathbb Q\). It does not require classifying every rational
point of every coarse moduli curve.

\paragraph{What is proved here.}
We give a finite unit calculation, a criterion for transporting
marked data between primes, and conditional exclusion tests.
The inputs are deliberately separated from the last steps of the
proofs. For example, testing a minor in a finite field does not
certify that its entries are the correct local heights. Likewise,
an upper bound obtained by inserting a new weight into a numerical
formula requires a proof that the formula holds for that weight.
The latter issue is particularly important below 367. The weights
and local hypotheses used in each range are specified separately.
The working draft and the numerical data were generated primarily
by AI, as detailed at the end of the paper.

\section{One global marking and several local tests}\label{sec:units}

Write \(K=\mathbb Q(\zeta_p)\), \(K^+=\mathbb Q(\zeta_p+\zeta_p^{-1})\)
and \(d=(p-1)/2\). Choose a generator \(r\) of
\(\Gamma=\mathbb F_p^\times/\{\pm1\}\) and put
\(\eta_a=(1-\zeta_p^a)(1-\zeta_p^{-a})\).
Here \(r\) denotes a residue class, unrelated to the real parameter
used in the height estimates.

\begin{proposition}\label{prop:units}
At every prime \(37<p<367\), the \(d-1\) real units
\(u_i=\eta_{r^i}/\eta_1\), \(1\le i<d\), give a basis of the real
unit group modulo \(p\)-th powers. In particular \(p\) does not
divide the class number of \(K^+\).
\end{proposition}
\begin{proof}
For a prime \(q=mp+1\) and \(z\) of order \(p\) modulo \(q\), let
\(a_j\in\mathbb F_p\) be defined by
\[
 z^{a_j}=\big((1-z^{r^j})(1-z^{-r^j})\big)^m
 \quad\text{in }\mathbb F_q^\times,\qquad 0\le j<d .
\]
The \(d\) reductions have entries \(a_{j+i}-a_j\) on the units
\(u_i\), with indices modulo \(d\). Column sums vanish. On the
augmentation subspace \(\sum x_i=0\), the map
\(x\mapsto(\sum_i a_{j+i}x_i)_j\) sends the vector
\((\omega^{ik})_i\) to
\((\omega^{-jk})_j\sum_i a_i\omega^{ik}\), where
\(\omega=r^2\) has order \(d\). Thus full rank is equivalent to
nonvanishing of all \(d-1\) sums for \(1\le k<d\).
It also suffices to take the determinant after deleting the last row.

Here is a bounded calculation specifying the entire search. In
each range the endpoints are included. All powers of \(z\) use
residues modulo \(p\) as exponents.
\begin{quote}\small
For each prime \(p\) from 41 to 359, take the least integer \(r\ge2\)
whose square has order \(d\). For even \(m\) from \(2\) to
\(\lfloor10972/p\rfloor\), skip composite \(mp+1\).
Take the first \(z=b^m\ne1\bmod q\), testing \(b=2,\ldots,q-1\).
Index the list \(1,z,\ldots,z^{p-1}\) from zero and use it to find
the \(a_j\). Stop at the first \(q\) with every sum nonzero.
\end{quote}
All sixty searches succeed. The largest \(q\) is \(10973\), at
\(p=211\), with \(r=2,\ z=10871\) and determinant \(183\bmod211\).
The two checks in the accompanying data use Fourier sums and direct
elimination, respectively. The unit rank is \(d-1\). The prime
conductor circular unit index formula \cite[Chapter~8]{Washington}
gives index \(2^{d-1}h(K^+)\) for the subgroup generated by
\(-1\) and these units, since the usual generators have been squared.
This proves both assertions.
\end{proof}

\subsection{Kummer coordinates}
Let \(T\) be a non-split Cartan with \(\bar\rho_{E,p}\) valued
in \(N(T)\). Fix a nonsquare \(\nu\) in \(\mathbb F_p\).
Multiplication by a square root of \(\nu\) in the Cartan algebra
defines \(J\), up to sign. Write \(Q_J(v)\) for the exponent in
\(e_p(v,Jv)=\zeta_p^{Q_J(v)}\). It is an anisotropic binary quadratic
form since \(v,Jv\) are independent for \(v\ne0\).
Every nonzero value occurs \(p+1\) times by the norm description of
this form.

For an even \(k>0\) with \(2k<p-1\), choose integers \(e_a\)
on \(\Gamma\) such that \(e_a\equiv a^k\bmod p\) and
\(\sum_a e_a=0\). The power sum permits this choice. Put
\[
 U_k=\prod_{a\in\Gamma}\eta_a^{e_a},\qquad
 W_k=\prod_{0\ne v\in E[p]}\psi_2(v)^{e_{[Q_J(v)]}},
 \qquad \psi_2=2y+a_1x+a_3.
\]
The equal fibre sizes cancel the common factor in a change of
Weierstrass model.

\begin{lemma}\label{lem:global}
For \(37<p<367\) there is a unique \(\rho_k\in\mathbb F_p\)
such that \([W_k]=[U_k]^{\rho_k}\) in \(K^\times/K^{\times p}\).
\end{lemma}
\begin{proof}
Galois conjugation carries \(J\) to \(\pm J\). For an element
with cyclotomic character \(c\) the value of \(Q_J\) changes by
\(\pm c\). Thus \(W_k\in K^\times\), and both classes transform
by \(c^{-k}\). For this last assertion one may first compare
exponents modulo \(p\) in \(\mathbb Q(E[p])\). The degree over
\(K\) divides \(2(p^2-1)\), so taking norms descends the equality.

We check the ideal of \(W_k\). At a place away from \(p\) with
potentially good reduction, pass to a good model. Reduction of a
nonzero \(p\)-torsion point meets neither the origin nor the
two-torsion. Hence each factor on this model is a unit, also in
residue characteristic two. At a potentially multiplicative place
use a Tate curve after an extension of degree at most two. The
valuation of the Tate parameter \(t\) is divisible by \(p\), since
otherwise inertia contains a nontrivial unipotent on \(E[p]\).
Adjoining \(\zeta_p,t^{1/p}\) over the field of split multiplicative
reduction has degree prime to \(p\) by the same image condition.
With representatives \(\zeta_p^a t^{b/p}\), \(0\le b<p\),
the valuation of \(\psi_2\) for fixed \(b\ne0\) is independent of
\(a\). Indeed the two possible smallest positive orders in the Tate
expansion are \(b/p\) and \(1-b/p\) in units of the order of \(t\),
and they are distinct. For \(b=0,\ a\ne0\) the value is a unit.
Now \(\sum_{a\in\mathbb F_p} Q_J(a,b)^k=0\) modulo \(p\) by the
degree bound. This gives valuations divisible by \(p\), a condition
which descends through the indicated extensions. The unique prime
of \(K\) over \(p\) has invariant valuation, so the nontrivial
character forces the same divisibility there.

The ideal class of a \(p\)-th root of \((W_k)\) lies in the even
part of the \(p\)-torsion class group. This part vanishes by
Proposition~\ref{prop:units} and norm followed by extension of
ideals. Thus the class comes from units. The even part of the
units modulo powers comes from \(K^+\) by the same norm argument.
The map from the augmentation subspace on \(\Gamma\) taking
\([a]-[1]\) to the class of \(\eta_a/\eta_1\) is equivariant and,
by Proposition~\ref{prop:units}, an isomorphism. Each nontrivial
even character occurs once and the indicated \(U_k\) spans its
line. This proves the assertion.
\end{proof}

\subsection{Recovering a coordinate at a different place}
In a residue field containing \(\mu_p\), a local evaluation of a
unit class is obtained by raising it to the order of the multiplicative
group divided by \(p\). At a place with nonzero evaluation of \(U_k\)
the ratio of exponents recovers \(\rho_k\). Changing the chosen root
to \(\zeta_p^a\) multiplies both exponents by \(a^{-k-1}\).
Replacing \(J\) by \(sJ\) multiplies the numerator by \(s^k\).
Consequently the square \(J^2\) has to be calibrated across all
tables, even when only even \(k\) are used. Other division
polynomials require their own evaluation and descent checks.

\begin{lemma}[Extension of a partial label]\label{lem:extend}
Suppose each local table contains a row for every admissible
specialization of a global marked object. Each row records values
on a subset of the same global coordinates. Start with an allowed
set of labels on some coordinates. For a surviving label \(v\),
retain all rows agreeing with \(v\) wherever both are defined.
If in one table every retained row defines another coordinate
and all give the same value, adjoining this value to \(v\) loses
no global object. These steps may be iterated.
\end{lemma}
\begin{proof}
A hypothetical global object supplies a retained row at each
place. At the chosen place the new value is forced on that row,
and therefore on the global object. Induction proves the claim.
\end{proof}

In particular a vanishing local denominator leaves a coordinate
unspecified. Setting it equal to zero would invalidate this
argument. When a CM reference curve supplies a retained row, one
may transport its commuting order only after identifying the
marked specialization up to isomorphism. Equality of the
\(j\)-invariant alone does not identify the order with its action
on the chosen \(p\)-torsion. Section~\ref{sec:middle} gives an
example at \(p=283\).

\section{Residue discs at the primes from 41 to 211}\label{sec:discs}

We give a conditional criterion for the lower range. It separates two
questions. Which marked reductions can a rational point have? Once a
reduction is known, can its disc contain a second rational point?
The first question uses local readings of global classes. The second
uses the logarithm and a cyclotomic height on the Jacobian. We use the
modular quadratic Chabauty framework of Dogra and Le Fourn \cite{DLF},
the equationless approach and regular models of \cite{HLLMP}, and the
local height formalism of \cite{Jaswal}. The trace calculation below
follows the level \(71\) criterion of \cite{Zheng}. We state its inputs
explicitly because the computations at other levels use several
different ways of supplying them.

\subsection{Localisation and the choice of a centre}

Put \(X=X_{\rm ns}^+(p)\), \(J_X=\operatorname{Jac}(X)\), and
\(g=\dim J_X\). For each of the 35 primes in this range, take as
centres the inner CM markings \(y_D\) of discriminant \(-D\) with
\[
 D\in\{3,4,7,8,11,12,16,19,27,28,43,67,163\},
 \qquad \left(\frac{-D}{p}\right)=-1 .
\]
These orders have class number one. The action on \(p\)-torsion of
the order modulo \(p\) gives a nonsplit Cartan, preserved by conjugation
as an unordered structure. It therefore gives a rational marking.
There are 230 centre tests in total. The local calculations must cover
every putative non-CM point. A dimension count on the space of
correspondences would not imply this covering property.

Fix a nonsquare \(\nu\) modulo \(p\). Describe a marking by an axis
\(A\) with \(A^2=\nu I\), \(\operatorname{tr} A=0\), modulo sign.
At a good auxiliary prime \(q\equiv1\bmod p\), the condition on a
lift to a marked model is \(F A F^{-1}=\pm A\), where \(F\) is
Frobenius. The scalar case requires \(p^2\mid 4q-t^2\) for
\(t=\operatorname{tr} F\). Indeed, subtracting a scalar lift gives
an endomorphism divisible by \(p\), and translation leaves the
discriminant unchanged. When this case is excluded, nonzero trace
modulo \(p\) forces commutation. There is then one axis for nonsquare
discriminant and none otherwise. At trace zero modulo \(p\) the
anticommuting axes number \((p-1)/2\) in the split case and
\((p+1)/2\) in the nonsplit case. In an eigenbasis this amounts to
fixing the product of two off-diagonal entries. In the nonsplit case
one instead fixes the norm of the coefficient of \(x\mapsto ax^p\)
on \(\mathbf F_{p^2}\), and there is also one commuting axis.
At the elliptic values one must count Frobenius-stable automorphism
orbits. Equivalently one takes fixed points for all twists with
the stabiliser weights. The cusps must be included as well.

For clarity, a typical reading uses
\(Q_A(v)=\log_{\zeta_p} e_p(v,Av)\) and an even exponent \(k\).
Choose symmetric integral lifts of \(a^k\) on
\(\mathbf F_p^\times/\{\pm1\}\) with sum zero. Weight the values
of a division function at nonzero \(v\) by these exponents at
\(Q_A(v)\). The common scale of a change of model disappears since
the norm shells have equal sizes. The localisation input is the
comparison of these products modulo \(p\)-th powers with the
corresponding cyclotomic units, including the local formula at each
place used. In particular, only a nonzero unit reading can be divided
out. A choice of pairing root, model and axis must work simultaneously
in all retained columns.

At the bad prime use the smooth loci of multiplicity-one components
of a regular model as in \cite{HLLMP}. A section has intersection one
with the total fibre, so it cannot meet a higher multiplicity
component or a node of the normal crossings model. Suppose an arm
has coordinate \(x\in\mathbf F_p\), with readings \(f_k(x)\),
and a marked good row prescribes \(b_k\) after the allowed changes
of scale. The possible parameters are the roots of
\[
 \gcd\bigl(X^p-X,\ f_k(X)-b_k\ (k\text{ retained})\bigr).
\]
Equivalently one can exhaust the rational parameter values.
A special arm may use a square or cube of a deformation coordinate.
The full coarse parameter line, including zero, has to be covered.
For instance, at level \(103\) sampling only the squares on the
\(1728\) arm would give just 52 values. At levels \(139\) and \(211\)
a comparison up to an additional common scalar leaves a spurious
row. The absolute normalisation removes it.

\subsection{The local implication of a height pairing}

Fix the good prime \(q\ge5\) used for integration. Let
\(\mathcal L\) be the lattice of integral regular differentials at
\(q\). Use rows in its dual, with correspondences acting on the
right. A bar denotes reduction modulo \(q\).

\begin{hypothesis}\label{hyp:disc-inputs}
For a centre \(y\) and the rational points assigned to it we require
the following data.
\begin{enumerate}
\item The point has the same marked reduction at \(q\) as \(y\),
with an integral parameter \(\tau\) vanishing at \(y\). At each bad
prime the two sections meet the same geometric component in its
smooth locus, or the possible intersection corrections are supplied
separately.
\item The scaled logarithm \(\kappa=q^{-1}\log_{J_X}\) is integral
on the rational classes in use. The cyclotomic height, for an integral
isotropic Hecke-stable splitting, satisfies
\[
 h_q(P,R)=q\,\beta(\kappa P,\kappa R)
\]
with an integral bilinear form on the required lattice. Its reduction
and the reductions of the required logarithms are known. The
normalised third-kind differential \(\omega_D\) is integral on a
disc disjoint from the reduction of its support. If \(D\) has degree
zero in every geometric residue disc, then \(\omega_D\) is divisible
by \(q\) on that disjoint disc. These local assertions must hold also for divisors supported
on ramified points, as in \cite[Proposition 2.6 and Lemma 2.8]{Jaswal}.
\item The correspondences \(C_i\) are integral, symmetric, of
bidegree \((d_i,d_i)\), and commute with \(T_q\). They have finite
flat specialisation at \(q\), and their special fibres avoid
\((\bar y,\bar y)\). Write \(F_i=\Delta^* C_i\) on the generic
fibre, with the actual intersection multiplicities. Put
\(t_i=\operatorname{Tr}(C_i\mid H^0(X,\Omega^1))\).
We require \(\deg F_i=2d_i-2t_i\) and the local intersection
calculation for \(F_i-C_i(y)-C_i(z)\) described below.
\end{enumerate}
\end{hypothesis}

The second condition can be established by a rank bound
\(\operatorname{rank}J_X(\mathbf Q)\le g\), a unit
\(\det(I-T_q)\) on \(\mathcal L\), and \(g\) rational classes with
a unit determinant of reduced logarithms, together with a height
calculation. Indeed the determinant condition gives
\(q\nmid\#J_X(\mathbf F_q)\) by Eichler--Shimura. Multiplication by
this group order puts points in the formal group, proving integrality
of \(\kappa\). The logarithms then identify
\(J_X(\mathbf Q)\otimes\mathbf Z_q\) with \(\mathcal L^\vee\).
If \(V_1,V_2\) are two such basis matrices and \(M_{12}\) the
matrix of mixed heights divided by \(q\), the identity
\(V_1\beta V_2^{\mathsf t}=M_{12}\) recovers \(\beta\).
This requires integrality of the mixed heights after division.
The pairing itself may be singular modulo \(q\), as at level \(113\).
The nonordinary calculation at \(109\) needs a separate integral
splitting and local comparison. Invertibility of \(I-T_q\) alone
does not provide them.

For \(Z=\sum_i a_i C_i\) with \(\sum_i a_i t_i=0\), put
\[
 D_Z=\sum_i a_i(F_i-2C_i(y)),\qquad
 e=(\bar\omega/d\tau)(\bar y)_{\omega\ {\rm in\ a\ basis\ of}\ \mathcal L}.
\]
The degree of \(D_Z\) is zero. Write \(B_q=(q+1)I-T_q\) and
\(v(Y)=\bar\kappa[B_qY]\) for a rational divisor of any degree.
When \(I-T_q\) is invertible modulo \(q\), set
\[
 \begin{split}
 d_Z'&=\sum_i a_i\bigl(v(F_i)-2v(C_i(y))\bigr)(I-T_q)^{-1},\\
 L_Z&=(\bar\omega_{D_Z}/d\tau)(\bar y)-\bar\beta(e,d_Z'),
 \qquad Q_Z=\bar\beta(e,eZ).
 \end{split}
\]
Indeed \(B_q\) kills degrees and acts modulo \(q\) as \(I-T_q\)
on logarithms, so \(d_Z'=\bar\kappa[D_Z]\). One can also use the
latter expression directly.

\begin{proposition}\label{prop:disc-obstruction}
Assume Hypothesis~\ref{hyp:disc-inputs} and zero intersection
correction away from \(q\). If \(z\ne y\) is an assigned rational
point, one common \(s\in\mathbf F_q\) satisfies
\[
                    L_Z+sQ_Z=0
\]
for every allowed integral combination. In particular two rows
with nonzero determinant exclude a second point, as does a row
with \(Q_Z=0\) and \(L_Z\ne0\).
\end{proposition}

\begin{proof}
Let \(P=[z-y]\). By symmetry the divisor paired with \(z-y\)
is \(D_Z-Z(z-y)\). In the sign convention of
\cite[Lemma 3.1]{Jaswal}, the local height formula gives
\[
 \int_y^z\omega_{D_Z}-\int_y^z\omega_{Z(z-y)}
       = h_q(P,[D_Z])-h_q(P,ZP).
\]
Here is the cancellation used away from \(q\). On the relative
square of the smooth opens take the symmetric closure of each
correspondence. Its restriction along a section can acquire
vertical terms. Their orders are constant along the component
of the other variable and cancel between the two sections.
The same argument applies to restriction along the diagonal
and to the vertical correction of a degree-zero divisor.
The two self-intersection terms cancel those from the diagonal
restriction, and the two cross terms agree by symmetry.
This calculation requires proper generic intersections and the
indicated restrictions of the closures. At different components
one must retain the correction.

At \(q\) both supports avoid the centre disc. The two image
divisors \(Z(z)\) and \(Z(y)\) specialise with the same lengths
in every geometric disc. Thus the second integrand belongs to
\(q\mathbf Z_q[[\tau]]\,d\tau\) on the centre disc.
Write \(\tau(z)=qu\ne0\). Integration of the
regular basis gives \(\kappa P=u(e_0+O(q))\), where \(e_0\)
lifts \(e\). Indeed \(v_q(\tau(z)^m/(m+1))\ge1\) for \(m\ge1\).
Divide the identity in \(\mathbf Q_q\) by the full nonzero
\(\tau(z)\) and then reduce. The integrals give the first term
of \(L_Z\) and zero, respectively, while the heights give
\(\bar\beta(e,d_Z')-\bar u Q_Z\). This proves the assertion
with \(s=\bar u\), including the case \(s=0\).
\end{proof}

There are two qualifications about the linear algebra. First, the
trace condition is integral. Divide the trace row by its content
before reducing it. The kernel of a primitive integral row maps
onto its full reduced kernel, since the map to \(\mathbf Z\) splits.
For a zero trace row there is no restriction. If an additional
Hecke factor must be killed, require an actual integral self-adjoint
decomposition and the height and logarithm assertions on the retained
summand. Let \(B\) be the matrix over \(\mathbf Z_q\) imposing both
the trace condition and vanishing on the omitted factors. A unit
maximal minor of full row size lets one lift each reduced kernel
vector by lifting the free coordinates and solving in the pivot
columns. The identities for an integral basis of the trace kernel
can then be combined over \(\mathbf Z_q\) before reduction.
If \(L,Q\) represent the linear forms on the columns, the equations
on this full kernel are inconsistent precisely when
\(L\notin\operatorname{rowspan}(\bar B)+\mathbf F_q Q\).
Indeed \(L+sQ\) vanishes on the kernel precisely when it lies
in the row space. This also explains why one can use balanced
column values determined only up to a multiple of the trace row.
This argument at \(163,173,179,181\) requires the claimed actions on
the actual lifted factors. At \(173\) both omitted directions, with
residual labels \(321\) and \(174\), must be imposed. At \(193\)
the additional cancellation concerns a common ambiguity in a
truncated differential.

Second, if the off-\(q\) correction is \(q w_Z\) with \(w_Z\)
integral, fix the sign by writing the local integral difference
as the global height difference minus \(q w_Z\). Division by
\(q\) gives the necessary condition
\[
                s(L_Z+sQ_Z)+\bar w_Z=0 .
\]
For a nonzero correction vector modulo \(q\) this rules out
\(s=0\). For an exactly zero correction one uses
Proposition~\ref{prop:disc-obstruction}. A correction that merely
vanishes modulo \(q\) cannot be discarded after division by
\(\tau(z)\). At \(41\) the exceptional \(-7\) disc uses the
combination of the first equation and twice the second that
annihilates the vertical term exactly. Its divided equation forces
\(s=57\bmod83\). The residual pair in the undivided equations
modulo \(83\) is \((27,28)\) for the correction
\(36(-1/20,1/40)\) and \((62,52)\) for zero correction.
At \(61\) the five affected discs
use both signs of the recorded nonzero vector. These checks are
conditional on exhaustiveness of the component corrections.

\subsection{Third-kind values and an example at level 167}

Let \(C\) be the reduced sum of the cusps and \(M=K_X+C\) on the
good fibre. A source differential \(\eta_y\) can be balanced with
residue divisor \(\bar y-C/\deg C\). One must also fix its regular
part. In the Cartier method, if \(n=\#J_X(\mathbf F_q)\) is a unit
and \(\operatorname{div}(f)=n\bar D\) for an integral degree-zero
divisor, then \(d\log(f)/n\) is Cartier invariant and has the
prescribed residues. It is unique among such differentials when
\(I-\mathrm{Cartier}\) is invertible on regular differentials.
To identify the reduction of the normalised differential, take
a test disc disjoint from the reduced support of \(D\) and lift
\(f\) to a unit in the local ring at its reduction. The difference
between \(nD\) and the principal divisor of the lift specialises
to zero, so the local divisibility hypothesis applies on this disc.
Normalisation on principal divisors now gives equality of the
reduced expansions, which determines the rational differential.
For the source \(\eta_y\) the test disc must avoid \(\bar y\).
Rational residue coefficients with denominators prime to \(q\) are treated
by clearing denominators. Pullback multiplies residues by
ramification indices, and trace sums them. Both operations must
respect the chosen normalisation.

Here are details of one test. At \(p=167\) take \(q=2339\),
\(\nu=5\) and \(\zeta_p\mapsto11\). The good table has
\(1105+38\cdot85+83=4418\) marked rows including the cusps.
The bad table uses eleven rational supersingular arms with 167
parameters each. At the two elliptic ends the coordinates are
\(j/(256p^3)\) and \((j-1728)/p^2\) modulo \(p\).
These coordinates concern the regular model at \(p\).
On the good fibre the inner CM axis is preserved by every
elliptic automorphism, so the coarse local parameter at either
elliptic centre is \(j-j(y)\). In general the coarse ramification
index over the \(j\)-line is
\(\lvert\operatorname{Aut}(E)\rvert/
\lvert\operatorname{Aut}(E,A)\rvert\), obtained by taking the
two stabiliser quotients of a common fine parameter.
The localisation test with the third division polynomial leaves
the ten inner CM centres. In particular the first four even
weights alone leave two further candidates, which the fifth removes.

For \(r\in\{25,29,33,39,45\}\) let \(U_r\) retain all axes
\(A'\) on the same elliptic curve satisfying
\(\operatorname{tr}(AA')/(2\nu)=\pm r\). Use both geometric
orbits if the relation splits. This is symmetric and compatible
with transport by prime-to-\(p\) isogenies. Each chosen
correspondence has degree 168 on either side. The fixed-point
check excludes elliptic fixed branches. At a cusp the translation
parameter in a suitable basis satisfies \(w^2=2\nu(1\pm r)\).
There are four nonzero solutions for each of these angles.
Each gives contact order one since the two parameters differ by
a nontrivial \(p\)-th root of unity. Hence
\[
 \Delta^*U_r=4C,\qquad
 t_r=(2\cdot168-4\cdot83)/2=2,\qquad U_r C=168 C.
\]
For an integral difference \(Z\) the common fixed divisor cancels,
\(ZC=0\), and \(D_Z=-2Z(y)\). Thus one can compute the third-kind
term by taking the same difference of \(-2U_r\eta_y\).
Omitting the fixed divisor in an individual column would give the
wrong degree.

Here \(g=1093\) and \(\deg M=2267\). The sufficient inequality
\(\deg M-168\ge2g\) for a general denominator construction fails.
Instead, use the supplied sections \(\lambda\in H^0(M)\),
\(A_r\in H^0(2M)\), with \(\lambda(\bar y)=1\) in a chosen
frame. The discrepancy \(\lambda(-2U_r\eta_y)-A_r\) is a
section of \(2M+U_r(\bar y)\), of degree 4702. Vanishing of its
first 83 coefficients at each of the 83 cusps proves the identity,
since \(6889>4702\). This check requires the stated pole bound
and the actual residue multiplicities. The logarithmic frames at
the cusps differ from the Tate frame by the cusp width \(167\).

For the centre of discriminant \(-3\), the first three columns
of the numerical input, taken modulo 2339, are
\[
\begin{array}{c|rrr}
 r&25&29&33\\ \hline
 \text{balanced differential value}&286&1120&1531\\
 \text{linear height value}&1900&2178&2301\\
 \text{quadratic height value}&666&171&1165
\end{array}
\]
Only differences of the first two rows across correspondences
are used. Subtracting column 25 from columns 29 and 33 gives
the two rows \((L_Z,Q_Z)=(556,1844),(844,499)\).
Their determinant is \(541\bmod2339\), excluding a second point.
The height input here uses the mixed pairing of the \(-3,-4\)
centres. Both are supersingular at \(q\), so separation by reduction
type is unavailable. The marked intersection test requires a positive
multiple of \(p^2q\) at most \(3n^2\) for a collision of index \(n\).
For \(n\le1176\) this is impossible since
\(3\cdot1176^2=4148928<65232371=p^2q\).
The use of that test, the vertical terms in the mixed height and
the rational rank bound remain inputs to the computation.

\begin{corollary}\label{cor:low-discs}
Assume the localisation, rank and height inputs just described,
including the indicated modifications at the exceptional levels,
the completeness of the component corrections and the correctness
of the numerical inputs in \texttt{low/discs.json}. Then none of
the 35 levels in Table~\ref{tab:low} has a non-CM rational point.
\end{corollary}
\begin{proof}
We give the finite verification in \texttt{low/check.py}. It
enumerates the primes and recovers the 230 indices \(D\) by the
Legendre symbol test. For each centre it forms \(L=\nu-H\) and
\(Q\) on the selected combinations. Here \(\nu\) denotes the
differential values in the data file. At \(41\) through \(71\)
and at \(149\) both equations are supplied after combination.
At \(89,97,101,109,113\) only the differential value is supplied
after combination. Where coefficient rows are given, the script
checks the trace constraints, any extra vanishing conditions and
a unit maximal minor of the constraint matrix. For each of the
230 systems it enumerates \(0\le s<q\) and finds no simultaneous
zero of \(L+sQ\). It also rejects the exceptional corrections at
\(41\) and \(61\) by the undivided equations above. A non-CM
point would differ from its assigned centre and would supply just
such a solution by Proposition~\ref{prop:disc-obstruction} or its
version with correction.
\end{proof}

\begin{table}[htbp]\centering\small
\caption{Good primes in the localization data and expected CM centres. Each $D$ denotes discriminant $-D$. The auxiliary primes in this table need not certify the unit index.}\label{tab:low}
\begin{tabular}{rlrl}\toprule
$p$ & Good primes & Count & $D$\\\midrule
41 & 83, 739 & 8 & 3, 7, 11, 12, 19, 27, 28, 67\\
43 & 173, 431 & 4 & 4, 11, 16, 67\\
47 & 283, 659 & 8 & 3, 4, 7, 8, 12, 16, 27, 28\\
53 & 107, 743 & 6 & 3, 8, 12, 19, 27, 67\\
59 & 709, 827 & 9 & 3, 4, 7, 12, 16, 19, 27, 28, 163\\
61 & 367, 977 & 6 & 7, 8, 11, 28, 43, 67\\
67 & 269, 1609 & 4 & 4, 16, 19, 163\\
71 & 569, 853 & 8 & 3, 4, 8, 12, 16, 19, 27, 43\\
73 & 293, 439 & 5 & 7, 11, 28, 43, 163\\
79 & 317 & 7 & 4, 8, 11, 16, 19, 67, 163\\
83 & 167, 499 & 8 & 3, 4, 7, 11, 12, 16, 27, 28\\
89 & 179, 1069 & 8 & 3, 7, 12, 19, 27, 28, 43, 163\\
97 & 389, 971 & 4 & 7, 19, 28, 67\\
101 & 607, 809 & 9 & 3, 7, 8, 11, 12, 27, 28, 67, 163\\
103 & 619, 1031 & 7 & 4, 7, 8, 16, 19, 28, 163\\
107 & 643, 857 & 8 & 3, 4, 11, 12, 16, 19, 27, 163\\
109 & 1091, 2399 & 5 & 8, 11, 19, 67, 163\\
113 & 227, 1583 & 6 & 3, 12, 19, 27, 43, 67\\
127 & 509 & 6 & 4, 8, 11, 16, 19, 163\\
131 & 263 & 9 & 3, 4, 7, 11, 12, 16, 27, 28, 43\\
137 & 823 & 6 & 3, 12, 27, 43, 67, 163\\
139 & 557 & 7 & 4, 7, 11, 16, 28, 67, 163\\
149 & 1193 & 7 & 3, 8, 11, 12, 27, 43, 163\\
151 & 907 & 6 & 4, 8, 11, 16, 19, 43\\
157 & 1571 & 5 & 7, 8, 28, 43, 163\\
163 & 653 & 3 & 4, 16, 43\\
167 & 2339 & 10 & 3, 4, 7, 8, 11, 12, 16, 19, 27, 28\\
173 & 347 & 8 & 3, 7, 8, 11, 12, 19, 27, 28\\
179 & 359 & 8 & 3, 4, 12, 16, 19, 27, 43, 67\\
181 & 1087 & 5 & 7, 8, 19, 28, 163\\
191 & 383 & 9 & 3, 4, 8, 12, 16, 27, 43, 67, 163\\
193 & 773 & 3 & 11, 19, 163\\
197 & 3547 & 6 & 3, 8, 11, 12, 27, 67\\
199 & 797 & 6 & 4, 7, 8, 16, 28, 43\\
211 & 2111 & 6 & 4, 11, 16, 19, 43, 163\\
\bottomrule\end{tabular}\end{table}

\section{A conditional comparison at the primes from 223 to 283}
\label{sec:middle}

Fix one of the primes in the table below.  Suppose that a non-CM elliptic
curve over \(\mathbb Q\) has mod \(p\) image in a nonsplit Cartan
normalizer.  Choose a trace-zero generator \(J\) of the Cartan algebra
with \(J^2=\nu I\), for a fixed nonsquare \(\nu\).  Its sign is immaterial.
Write
\[
 \frac{j}{1728}=\frac{V}{L},\quad L>0,\ (V,L)=1,\quad U=L-V,
 \quad H=\log\max\{L,|V|,|U|\}.
\]
Set \(d=H-\log L\) and \(h=h(j)\), so that \(h\le H+\log 1728\).
At primes \(\ell\ge5\), \(\ell\ne p\), of potentially good reduction
with nontrivial projective inertia, let \(S_-\) sum \(\log\ell\) where
some inertia element negates \(J\), and \(S_+\) sum it at the other
such primes.  Put \(S=S_-+7S_+/5\).

We give a conditional criterion.  The construction uses the diagonal
correspondences of \cite[\S\S6--11]{Wang}.  Applying their geometric
and analytic estimates at the primes here, with the weights below,
is a separate hypothesis.  The numerical range of the final theorem
of \cite{Wang} does not cover these primes.

\subsection{Two weights from a single relation}

Put \(A=pr,\ B=p/r\).  Let \(b_0,\ldots,b_{20}\) be obtained by dividing
the entries of this array, in row order, by \(10^{16}\).
{\small
\[
\begin{array}{rrr}
10000000000000000&-2274173445604068&-817385622785824\\
31917811682097&725960490461210&-850649019053974\\
2711630439565206&-6763225592389301&12541842190805264\\
-19409277479203300&24888810267799597&-28306755080715278\\
34634985941558969&-49048702596228848&67403939900575196\\
-75385951450882107&62622314636513172&-36483050437551889\\
13980828675900969&-3152684549726431&316627747874625
\end{array}
\]}
We call this choice W20.  Define
\[
 P(X)=\sum_i b_i X^i/i!,\quad Q(Y)=\sum_j d_j Y^j/j!,\quad
 d_j=(-1)^j\sum_{i\ge j}\binom{i+1}{j+1}b_i .
\]
For integral degree \(k>0\) the anticommuting and commuting planes
\(XJ=-JX\) and \(XJ=JX\) receive respectively the weights
\[
 F(k)=e^{-2\pi k/A}P(2\pi k/A),\qquad
 G(k)=r^2 e^{-2\pi k/B}Q(2\pi k/B).
\]

\begin{lemma}\label{lem:middle-weights}
Suppose the Gaussian zero relation on rational cohomology of
\cite[(6.1)]{Wang} holds in a neighbourhood of \(A\), with polynomial
growth of the correspondence operators.  Then \(F,G\) give a zero
relation which is a coefficientwise limit of positive rational
relations on finite supports.  For \(k\ge0\),
\[
 0<F(k)\le3e^{-\pi k/A},\qquad
 0<G(k)\le2r^2e^{-\pi k/B}.
\]
\end{lemma}

\begin{proof}
Replace \(A\) by \(A/(1-u)\) in the identity and apply
\(\sum b_i[u^i]\).  The second exponential acquires the factor
\((1-u)^{-2}\exp(-Yu/(1-u))\), which gives exactly \(d_j\).
The series converge normally on \(|u|\le1/4\), by exponential decay.
For reproducibility, the rational positivity test is as follows.
Test \(P,Q\) and \(C\sum_{i=0}^{40}(X/2)^i/i!-R(X)\) for
\((C,R)=(3,P),(2,Q)\).  For each test polynomial \(\sum a_iX^i\)
of degree \(n\), start with \(v_i=a_i/\binom ni\).  Accept a list
if all its entries are positive.  Otherwise form successive lists
of adjacent averages down to one entry, then recurse on the first
entries and the reversed last entries of these lists, including the
initial list.  The four leaf counts are \(39,27,11,10\).
This is midpoint subdivision of the Bernstein representation after
\(X=t/(1-t)\) and multiplication by \((1-t)^n\).

Fix a finite rational basis of the column span.  Exhaust the remaining
columns by finite sets, approximate their weights by positive rationals
with relative error tending uniformly to zero and solve for the basis
coefficients exactly.  Absolute convergence gives convergence on the
basis, hence eventual positivity there as well.
\end{proof}

\subsection{The diagonal inequality and local contributions}

Write \(R_s=r^s\sum_i b_i(s)_i/i!\), with the rising factorial convention,
and set
\[
 g=G(0)=R_2,\quad M=1+g,\quad \eta=R_1,\quad
 x=\sqrt{p/2}\,R_{1/2},\quad G_0=6(x-1).
\]
In particular \(G_0\) differs from \(G(0)\).  With \(H_i\) denoting
the harmonic numbers, put
\begin{align*}
 K&=6\left(\log B+g\log A+
   \sum_{i=1}^{20}b_i\left(-1/i+r^2(i+1)(H_{i+1}-1)\right)\right),\\
 \sigma&=12pM\log p/(p^2-1),\qquad \alpha=M-6\eta/(\pi p),\\
 S_C&=g+2\sum_{i=1}^{800}G(i^2)+10^{-24},\qquad
 m=12(S_C-g)+10^{-24},\\
 \delta&=\frac{24}{p}\sum_{i=1}^{800}iG(i^2),\qquad
 \Lambda=2\alpha+m/6-\delta .
\end{align*}
Here \(K\) is obtained by applying the coefficient functional to
\(6(\log B+r^2\log A)\).  The two scalar tails are bounded by
\[
 2\sum_{i>800}G(i^2)\le\frac{4r^2e^{-\pi801^2/B}}{1-e^{-\pi1603/B}},
 \quad
 24\sum_{i\ge1}F(p^2i^2)\le\frac{72e^{-\pi B}}{1-e^{-3\pi B}} .
\]
Both bounds are below \(10^{-28}\) at the listed widths.  In the
normal coefficient along the diagonal, a scalar \(i\) supplies one
factor of the normal parameter and at least \(i\) powers of the cusp
parameter of width \(p\).  Thus \(m\) bounds the normalized diagonal
multiplicity, counting both planes when \(p\mid i\), whereas \(\delta\)
uses only the commuting plane.  We take no saving from other branches
at the cusps.

Set \(X_a=p\eta/(2\sqrt a)-S_C\), write \([z]_+=\max(z,0)\), and reserve
\begin{align*}
 Z_\ell&=24\sum_{i=1}^{10}F(i^2\ell)+12[x/\sqrt\ell-S_C]_+,\\
 \mathcal R&=\sum_{5\le\ell<p}
 \min\{Z_\ell,6[X_\ell]_+,4X_1-7G_0/5\}\log\ell ,
\end{align*}
where \(\ell\) runs over primes.  Denote the additional finite
contribution by \(P_{\rm add}\), after subtracting any overlap with
\(G_0 S+\mathcal R\).

\begin{hypothesis}[Diagonal comparison]\label{hyp:middle-diagonal}
Assume the full-level correspondence identity, algebraization,
integrality, marked Green function estimate and local horizontal
orders of \cite[\S\S6--11]{Wang} apply to the finite relations of
Lemma~\ref{lem:middle-weights}, with the indicated limiting constants.
More precisely, assume the normalized leading coefficients are nonzero
algebraic numbers whose finite orders, summed with local degree weights,
have lower limit at least
\[
 G_0S+\mathcal R+P_{\rm add}-\Lambda\log\operatorname{den}(j),
\]
and whose archimedean logarithms have upper limit at most
\(\Lambda\log^+|j|+K+\sigma+E\).  The two allowed values of \(E\)
are \(E_0\) everywhere and \(E_1\) for \(d\ge10\), where
\begin{align*}
 E_0&=5.5M+m(\log p+7/6)+18\delta,\\
 E_1&=M(4\pi v+6(0.577216-\log(4\pi))-12\log V_a+0.1)\\
 &\quad+m\left(\log\frac p{4\pi a}+\frac{2\pi v+0.001}{6}\right)
      -\Lambda(2\pi v-0.001),\\
 &\hspace{18mm} v=2.7,\qquad a=1.7,\qquad
 V_a=(v+\sqrt{v^2-a^2})/2 .
\end{align*}
\end{hypothesis}

In this statement finite orders include the factor \(\log\ell\).
The same algebraic number must be used at every place at each finite
stage.  The product formula then gives
\begin{equation}\label{eq:middle-diagonal}
 G_0 S+P_{\rm add}\le\Lambda h+B_0+E,\qquad B_0=K+\sigma-\mathcal R .
\end{equation}
Coefficient extraction in the preceding lemma applies to identities
only.  In particular, it does not prove the marked upper estimate in
Hypothesis~\ref{hyp:middle-diagonal} by differentiation of an inequality.

Here is the finite horizontal sum used in the alternative calculation at 283. Other lower bounds in Table~\ref{tab:middle} may use different truncations.  Suppose a marked reduction at
\(q\ne p\) contains a commuting order of discriminant \(-D\).
For each \(y>0\), \(u\equiv Dy\bmod 2\), count
\(n=(u^2+Dy^2)/4\) if \(2\le n\le2048\) and \((n,pq)=1\).
The corresponding finite subsum before prior charges is
\begin{equation}\label{eq:middle-finite}
 \frac{24}{e}\log q\sum_{u,y} G(n).
\end{equation}
Indeed \((u+y\sqrt{-D})/2\) enumerates nonscalar elements of the order
up to sign, with multiplicity for equal norms.  Their kernels lift by
finite \'{e}taleness.  The horizontal estimate of
\cite[\S10.2]{Wang} gives \(24G(n)\) per sign class at unit depth.
At \(q\ge5\) we use depth \(1/e\), with \(e=3,2,1\) at residual
\(j=0,1728\), and elsewhere, respectively.  At either special value
we also deduct \(7G_0\log q/5\).  Several twists giving the same
bound justify a single contribution.  At \(5\le q<p\) the local
summand in \(\mathcal R\) must also be deducted if replaced.

\subsection{Spectral comparisons}

We specify which specialization of the spectral height inequality on
the projective line is required.  Use the comparison and change of field
in Theorem~10.2 and Lemma~10.3 of the absolute spectral height
inequalities \cite{Spectral}, as in the first version of \cite{Wang}.
Write \(t=V/L\).  The two covers are
\[
 t=-\frac{4z^3}{(z^3-1)^2},\qquad
 t=\frac{(9a-1)^3(1-a)}{64a},\quad a=z^N,\quad N=8\cdot3^\beta .
\]
The coefficient fields are respectively \(\mathbb Q\) and
\(\mathbb Q(\zeta_N)^+\).  Use a totally imaginary Galois field
containing all roots.  Fix a root before making local comparisons.
For an embedding indexed by \(s\) and a lift \(\gamma\), a row \(P_s\)
to be evaluated locally corresponds to the line \(\gamma^{-1}P_s\).
Stability requires that each line carry at most half the total mass.
Unstable roots require a separate estimate.

For the second cover use rows \((z^sP_i(a),P_i^*(a))\) before changing to flag coordinates. Here \(P_i^*(X)=X^iP_i(1/X)\) and
\(P_i\) is the primitive integral normalization of
\[
 N^i i!\sum_{k=0}^i
 \binom{i+s/N}{i-k}\binom{i-s/N}{k} X^k .
\]
Here \(0<s<N/2,\ (s,N)=1\).  The support is
\(|y-(2i+1)|<1-2s/N\), with measure \(dy/y^2\).
Only the row \((s,i)=(1,0)\) has a second layer, on the two intervals
of half-width \(b\) centred at \(2/3,4/3\).
The table gives the first truncation \(I=I_1\).
For example, the \(I=350\) truncations in increasing order of \(s\)
are \(350,310,290,250,230,190,169,129,109,69,49,9\).

\begin{lemma}\label{lem:middle-factorial}
Let \(m_3=v_3(a-1)\ge\beta+1\), \(c=m_3-\beta\), \(w=c-1/2\),
and \(e_i=2i+1\).  The two coordinates have common valuation at least
\(b_i'=\beta i+v_3(i!)\).  After removing this content the contact
with the corresponding root-of-unity flag has valuation at least
\(e_iw\).
\end{lemma}

\begin{proof}
Put \(Y=a-1\) and \(z=\omega(1+Y)^{1/N}\) using the convergent
binomial branch.  The constant term of the displayed polynomial in
\(X\) is a 3-adic unit.  Vandermonde convolution gives its coefficient
of \(Y^j\) after translation by 1 as
\[
 A_j=N^{i-j}\binom{2i-j}{i}\frac{i!}{j!}
        \prod_{k=i-j+1}^i(Nk-s).
\]
The reverse polynomial replaces \(s\) by \(-s\).  Hence the coordinate
bound follows from \(cj\ge v_3(j!)\).  The Pad\'e identity cancels
degrees below \(e_i\) in
\((1+Y)^{s/N}P_i(1+Y)-P_i^*(1+Y)\).
For \(n\ge e_i\) each remaining term satisfies
\begin{align*}
 v_3\left(A_j\binom{s/N}{n-j}Y^n\right)-e_iw
 &\ge b_i'+c(n-e_i)+e_i/2-v_3(n!)\\
 &\ge b_i'+w(n-e_i)+1/2 .
\end{align*}
Here \(j!(n-j)!\mid n!\) and \(2v_3(n!)\le n-1\).
This bounds the convergent tail and proves the assertion.
\end{proof}

Thus the additional integrated content on this branch may be taken as
\[
 E_3=\frac N2\sum_s\sum_{i=1}^{I_s}v_3(i!)
 \left(\frac1{Ni+s}-\frac1{N(i+1)-s}\right).
\]
The second layer contributes zero to this expression.  Only one
of the four \(a\)-branches receives this gain.

\begin{hypothesis}[Cover estimates]\label{hyp:middle-cover}
For \(H\ge80\) assume the spectral comparisons, including the
unstable-root bounds, local transfer and wild-place estimates, give
\[
 H\le C+u\{S(U,1)+4S(V,1)/3+2S(V,2)/3\}+fh/p^2,\qquad u>0,
\]
where \(S(W,k)=\sum_{\ell\ge5,\ \ell\ne p,\ v_\ell(W)=k}\log\ell\).
Use the sextic constants for \(d\le10\) and \(d\le t_0\), respectively,
and the degree \(4N\) constants for \(d\ge t_1\).
Assume the inertia exclusions of \cite{Wang} at these levels.  Each \(U\)-term occurs in \(S_-+S_+\), both \(V\)-terms occur in
\(S_+\), the corresponding valuations at \(p\) are excluded, and
every pole away from \(2,3,p\) has order divisible by \(p\).
\end{hypothesis}

The braces are at most \(S\) by coprimality.
On the high range \(p>3N\) exceeds both pole multiplicities \(N,3N\),
and \(f=0\).  The sextic comparison uses calibration \(p\) through
269 and 600 thereafter, with \(f=0\) through 269 and
\(176,165,158,154\) in increasing order thereafter.
Each sextic intercept includes a further allowance of \(2.4\) for
the simplified calculation at 3.  Only one intercept is used at a time.

\subsection{Elimination of the additive support}

\begin{proposition}\label{prop:middle}
Assume Hypotheses~\ref{hyp:middle-diagonal} and
\ref{hyp:middle-cover}.  Suppose also that the following finite
inputs hold at the given prime.
\begin{enumerate}
\item The selected unit projections determine common global labels.
The local tables cover every possible marked reduction and cusp,
and all surviving preimages justify the orders, depths and net
contributions used in the lower column, so that \(P_{\rm add}>L_*\).
\item The numerical enclosures for the weight and cover constants in the accompanying data are valid for these comparisons.
\end{enumerate}
Then the nonsplit normalizer case is impossible at that prime.
\end{proposition}

\begin{table}[htbp]\centering\small
\caption{Four bounds per prime. The high range starts at $t_1$. The preceding range ends at $t_0=t_1$ except for $p=271$, where $t_0=17$. Upper bounds are rounded up.}\label{tab:middle}
\begin{tabular}{rrrrrrrr}\toprule
$p$ & $1000r$ & $N$ & $I$ & $b$ & $t_1$ & $L_*$ & $U_*$\\\midrule
223 & 250 & 72 & 750 & .04 & 20 & 6424 & 5875.139\\
227 & 250 & 72 & 1000 & .065 & 18 & 4053 & 4023.083\\
229 & 250 & 72 & 1000 & .072 & 17.25 & 3717 & 3694.489\\
233 & 245 & 72 & 1000 & .072 & 17.25 & 3753 & 3683.043\\
239 & 240 & 72 & 350 & .080 & 18 & 3245 & 3182.590\\
241 & 245 & 72 & 350 & .085 & 17.5 & 3087 & 3022.920\\
251 & 270 & 72 & 350 & .0881 & 17.5 & 3162 & 3140.479\\
257 & 245 & 72 & 250 & .112 & 16 & 2531 & 2387.934\\
263 & 235 & 72 & 350 & .129 & 16 & 2360 & 2107.304\\
269 & 235 & 72 & 350 & .1392 & 16 & 2052 & 1982.094\\
271 & 230 & 72 & 350 & .1392 & 16 & 2181 & 2061.658\\
277 & 230 & 24 & 455 & .04565 & 15 & 1790 & 1749.354\\
281 & 228 & 24 & 455 & .0528 & 14 & 1621 & 1581.983\\
283 & 232 & 24 & 455 & .0528 & 14 & 1625 & 1583.597\\
\bottomrule\end{tabular}\end{table}

The two cutoffs coincide at the indicated cut except at 271, where
\(t_0=17,\ t_1=16\).  The lower column uses the original finite
subsets, which can vary with the surviving label.  In particular,
251, 257, 263 and 269 use only the main tables.  At 241, 277 and 281
the finite inputs include selected contributions at the torsion prime
or at 2 and 3.  Any extra depth must be certified in the marked
deformation parameter.  Counting labels alone does not certify the lower column.

\begin{proof}
For \(H<80\), \(h<88\), giving \(B_{\rm short}=B_0+E_0+88\Lambda\)
as an upper bound by \eqref{eq:middle-diagonal}.
For \(H\ge80\) use in turn the ranges \(d\le10\),
\(10\le d\le t_0\) and \(d\ge t_1\), with errors
\(E^{(i)}=E_0,E_1,E_1\), respectively.
Substituting \(H\ge h-\log1728\) in the cover bound gives
\begin{align*}
 P_{\rm add}&\le B_i-\Delta_i h,\qquad
 \Delta_i=\frac{G_0}{u_i}(1-f_i/p^2)-\Lambda,\\
 B_i&=B_0+E^{(i)}+\frac{G_0}{u_i}(C_i+\log1728).
\end{align*}
To check the numerical step, write each supplied interval as
\([a-b,a+b]\). Use the lower endpoint of \(G_0\) and the upper
endpoints of \(u_i,\Lambda\) for a lower bound on \(\Delta_i\).
For the intercepts use the opposite endpoints and the lower endpoint
of \(\mathcal R\). Bound \(\log1728=3(\log(3/2)+3\log 2)\) from above
using, for \(k=5,3\),
\[
 \log\frac{k+1}{k-1} \le
 2\sum_{j=0}^{35}\frac{k^{-2j-1}}{2j+1}
       +\frac{2k^{-73}}{73(1-k^{-2})}.
\]
This follows by bounding the tail of the series for
\(2\operatorname{arctanh}(1/k)\). The rational checks in
\texttt{middle/compare.py} give \(\Delta_i>0.000055\) in all 42
cases. All 56 upper bounds are strictly below their corresponding
\(U_*\). The minimum of \(L_*\) minus the unrounded maximum at the
same level exceeds \(21.5217\). Since \(h\ge0\) and \(t_1\le t_0\),
this contradicts the lower bound in every range.
\end{proof}

For example at 251, \(G_0=24.35331461\ldots\) and
\(\Lambda=3.53696266\ldots\).  The high row gives
\(u=6.82303282\ldots\), \(C=910.48786954\ldots\).
The four upper bounds are \(251.157\), \(1974.275\), \(3012.610\) and \(3140.479\),
respectively.  The smallest positive slope in the table occurs
instead at 277, where the high row gives
\(0.00005505<\Delta_i<0.00005506\).  Rounding \(u\) before
the comparison could affect the sign.

\begin{remark}[An alternative finite input at 283]
Replace only the lower-column calculation at 283.  Take \(\nu=-1\)
and assume the marked tables for the Kummer coordinates
\((\rho_2,\rho_4,\rho_8)\) are correct.  At 1699 and 6793 the
intersection, including cusps, consists of six vectors.  The pairs
of discriminant and residual \(j\) at 1699 are
\((-4,29)\), \((-7,23)\), \((-11,1212)\), \((-16,365)\),
\((-28,834)\) and \((-163,1250)\).
Each rational CM reference curve has a global vector by Lemma~\ref{lem:global} since \(p\)
is inert in its order.  Its first-table \(j\) identifies that vector
uniquely.  At these two places and 9623 the preimages are unique
per twist.  Thus specialization transports the commuting order
with the marking, including at supersingular reductions.

Only the last branch needs three further places.  Its vector is
\((271,175,85)\).  Applying Lemma~\ref{lem:extend} at 521, the pair \((\rho_2,\rho_8)=(271,85)\)
forces the marked model with \(j=232\) and gives \(\rho_{14}=31\).
At 1087 the eighth unit projection vanishes.  The pair
\((\rho_2,\rho_{14})=(271,31)\) instead forces \(j=7\).
At 1459 the original pair forces \(j=365\) with trace \(-72\).
Here uniqueness refers to the marked preimage in each auxiliary
table.  Applying \eqref{eq:middle-finite} gives respectively
\(459,461,461,461,461,459\) sign classes at
\(1699,6793,9623,521,1087,1459\).  With \(r=0.232\) their total
exceeds \(1641.7417\).  Each other branch exceeds \(2541\) on
the first three places after the special-value deduction.
This alternative needs the stated unit and table data, but no
local parameter enumeration at 283 and no extra depth.
\end{remark}

\section{The diagonal argument at and above 293}\label{sec:upper-fixed}

There are two different uses of \cite{Wang} in this range. At the upper
end we need only the descent proposition of Section~12 of version~2.
Below its endpoint we give a conditional calculation at eleven primes.
Throughout this section all references to equation numbers in Wang are
to version~2.

\begin{proposition}\label{prop:upper-twist}
Assume the descent proposition of \cite[Section~12]{Wang}. If
\(p\ge367\) and \(E/\mathbb Q\) has no complex multiplication, its
modulo \(p\) image cannot lie in the normalizer of a nonsplit Cartan.
\end{proposition}

\begin{proof}
Write \(T=\mathbb F_{p^2}^{\times}\) in its multiplication representation.
Under the contrary assumption let \(\chi\) be the character of
\(N(T)/T\) pulled back to the absolute Galois group. Complex conjugation
is an involution of determinant \(-1\) by the Weil pairing. Its two
eigenvalues are distinct and rational over \(\mathbb F_p\), whereas an
element of \(T\) with a rational eigenvalue is scalar. Thus \(\chi\)
is nontrivial.

Take \(J\) to be multiplication by any nonzero element of trace zero
in \(\mathbb F_{p^2}\). Then \({}^{\sigma}J=\chi(\sigma)J\).
For \(F=E^\chi\) choose a geometric isomorphism
\(\iota:E\longrightarrow F\) with
\({}^{\sigma}\iota=\chi(\sigma)\iota\). Consequently
\(\iota|_{E[p]}\circ J\) is an isomorphism of the full Galois modules.
The descent proposition permits both square classes of the Weil
multiplier. The curves are geometrically isomorphic, so the proposition
gives a rational isogeny. Yet
\(\operatorname{Hom}_{\overline{\mathbb Q}}(E,F)=\iota\mathbb Z\)
has zero invariants because \(\chi\ne1\).
\end{proof}

The endpoint is inclusive. For example, at 367 one may take \(J^2=-1\)
and \(\det J=1\). The argument uses no estimate for geometrically
nonisogenous curves. The passage from the normalizer exclusion to
surjectivity uses the image dichotomy in \cite[Theorem~1.5]{FL}.

\subsection{What has to be transferred below 367}

We specify the inputs to the finite comparisons. In particular no
conclusion of the descent proposition is applied outside its stated range.
Write \(j=a/b,\ j/1728=V/N\) in lowest terms with positive denominators,
and put
\[
 \begin{gathered}
 L=\log b,\quad c=\log1728,\quad d=\log\max(1,|V/N|,|1-V/N|),\\
 H=\log N+d,\quad
 h^\dagger=\max(h(j),L+22).\end{gathered}
\]
Then \(b\mid N\mid1728b,\ H\ge L+d,\ h(j)\le H+c\). Let
\(S_-,S_+\) count, with weights \(\log\ell\), the potentially good
places \(\ell\ge5,\ \ell\ne p\) with nontrivial projective inertia.
The minus sign means that some inertia element reverses \(J\), the plus
sign that all fix it. Set \(S=S_-+1.4S_+\), except at 331 where we
use \(S=S_-+S_+\).

\begin{hypothesis}\label{hyp:upper-transfer}
For the primes and widths below we assume the following inputs.
\begin{enumerate}
\item The local restrictions of \cite[(1.3), (1.5), Section~10.4]{Wang}
and the rational height bound (2.1) hold in the indicated normalizer
case.
\item The positive correspondence identity, algebraization and
integrality of the normalized leading coefficient, conjugate averaging,
archimedean bounds and local multiplicities of
\cite[Sections~6--11]{Wang} apply at the fixed parameters used below.
At 293 the corresponding input is the two-weight comparison with
the degree twenty polynomial used in the preceding height argument.
For the five primes from 337 to 359 we also require Wang's small-prime
lattice estimates, including the projected lattice and its full inverse
image in (11.7), the wild inertia analysis and the estimate at \(p\).
\item For the six primes through 331 we assume the marked reduction
data specified below. This includes the global unit comparison, the
coverage of all local models, the bad-place readout wherever used,
and the identification of commuting orders on the actual marked
fibres.
\end{enumerate}
\end{hypothesis}

Here are details of the numerical specialization. A pole away from
\(p\) has order divisible by \(p\) at a prime congruent to \(\pm1\)
modulo \(p\). The costs in Appendix~B vanish from 331 on. Since
\(2p>331\), only order \(p\) can contribute. Summing over all poles,
using \(9.649<1.4\cdot7.314\), gives
\begin{equation}\label{eq:upper-height}
 H\le C(d)+uS+\tau L,\qquad u=7.314,\qquad \tau=w(p)/p .
\end{equation}
At 331 projective inertia of order three is impossible since
\(3\nmid2(p+1)\), so the smaller coefficient suffices on both signs.
The bounds on \(C(d)\) we use are \(220.2\) everywhere, \(206\) for
\(d\le28\), and \(155.531\) for \(d\ge152\).

For the quartic weight put \(A=rp,\ B=p/r,\ J_1=823055/800000\),
\(\eta=1.03888\), and
\[
 \begin{gathered}W(x)=e^{-x}(1+.0948x+.0048x^2-.0182x^3+.00182x^4),\\
 F(n)=W(2\pi n/A),\quad G(n)=r^2W(2\pi n/B).\end{gathered}
\]
For a single fixed width construct the finite positive relations
before taking limits. At the cusp the scalar matrices with diagonal
\(b',b'\) and upper right entry \(pm\), \(0\le m<b'\), contribute
a full factor \(Q_2^{b'}-Q_1^{b'}\) per copy in the commuting plane.
Their distinct linear factors are monic in \(Q_2\), so division
preserves integrality degree by degree. On substituting
\(Q_2=Q_1(1+v)\), each copy saves \(b'\) in the order in \(Q_1\).
If \(p\mid b'\), remove the full diagonal multiplicity from both
planes and claim the saving only once. This retains (9.3) without
any further gain from mixed cusp factors.

With this normalization (9.4)--(9.10) bound the diagonal sum
\(\mathcal L\) by the expression below.
\[
\begin{aligned}
 \mathcal L&\le E_0+\lambda h^\dagger,\qquad
 K=6\eta r/\pi,\quad Z=2.001+1.4144J_1\sqrt{r^3p},\quad \lambda=Z-K,\\
 m&=6J_1\sqrt{2r^3p}+.001,\qquad h_W=-4(.0249)+(28/3)(.00273),\\
 E_0&=6(\log B+r^2\log A)+1.5(1+r^2)+6h_W-12
             +m(\log p-3.44)+22K .
\end{aligned}
\]
The numerical cutoff in the preprint \(B\ge3670\) cannot simply be retained.
For the quartic parameters here \(B>1900\). Writing
\(z=r^2\sqrt{B/2}\) and \(e_B=4\cdot10^9e^{-\pi B/4}\), the tests are
\(e_B<10^{-8}\), \(12ze_B+96e^{-3\pi B/2}<.001\),
\(6r<12\eta/\pi\), \(2+m/6<Z<4\), \(0<\lambda\), and
\[
 4\pi(1-6\eta r/(\pi p))-12p(1+r^2)\log p/(p^2-1)
       >12+.02(1+r^2).
\]
These are scalar checks on the use of the archimedean estimates.

\subsection{Six finite horizontal sums}

For \(293,307,311,313,317,331\), respectively, use widths
\(.225,.16,.16,.16,.16,.135\). At 293 take the degree twenty
weights \(F,G\) with the signed binomial dual on the commuting plane.
Here the estimate is \(\mathcal L\le E_0+\lambda h(j)\), with
\(E_0<107.383,\ \lambda<3.259170\), from the circular mean at
imaginary part \(2.7\) and radius \(1.7\), keeping the scalar cusp
sum through 800. No gain at \(2,3,p\) is included in this group.

Take \(m_*=16\) at 293, \(6\) at 331 and \(8\) otherwise. An inertia
element reversing \(J\) gives an order four automorphism \(U\).
The maps \(iU\) have depth at least \(1/2\). Set
\[
 g=12\sum_{i=1}^{m_*}F(i^2),\quad
 \epsilon=12\sum_{\substack{5\le\ell\le m_*\\ \ell\ {\rm prime}}}
           \log\ell\sum_{i\le m_*,\,\ell\mid i}F(i^2).
\]
At 331 round \(g\) down to \(23.17\). For a commuting order of
discriminant \(-D\) write \(a_D=D\bmod2\). The finite sum at \(\ell\)
uses one representative of each selected pair modulo sign. Its value is
\[
 \frac{24\log\ell}{e}\sum G(n),\qquad
 n=x^2+a_Dxy+(D+a_D)y^2/4,\quad
 |x|\le X,\quad 1\le y\le Y,\quad(n,p\ell)=1 .
\]
Here \(e=1\) at nonspecial reductions, \(3\) at \(j=0\) and \(2\) at
\(j=1728\). Distinct maps of equal norm keep their multiplicities.
For positive inertia the automorphism order gives \(D=3\) or \(4\).
The boxes \((24,22)\) at \(293,311,313\), \((25,25)\) at \(307,317\),
and \((14,14)\) at 331 give at least \(1.4g\log\ell\) whenever
required, or \(g\log\ell\) at 331. It suffices to test primes through
the maximal norm and the sum without deletions.

Write \(P\) for the additional marked contributions. At a special
centre subtract \(1.4g\log\ell\) (at 331, \(g\log\ell\)) before
adding the displayed sum, whether or not inertia was charged.
Under Hypothesis~\ref{hyp:upper-transfer} we have
\(P-\epsilon+gS\le\mathcal L\). The main boxes for the three groups
above are respectively \((68,48),(90,59),(55,45)\). Impose \(n<p^2\)
in the first group, including its extra places, and \(n<1987\) at 331.
The following lists specify the places
used for the lower bounds.
\begin{itemize}
\item At 293 use 587 and 1759, adding 3517 and 5861 for \(D=163\).
At 307 use 1229. At 317 use 8243, adding 9511 for \(D=163\).
At 331 use 1987 and 7283, omitting 7283 for \(D=4\).
\item At 311 use 1867. Add 47 for \(D=3\), 47 and 83 for \(D=67\),
and 47, 83, 89 and 113 for \(D=163\). At 313 use 1879, adding
83 for \(D=43\) and 83 and 103 for \(D=67\).
At these extra primes use \((36,12)\) and take the smaller of the CM
bound and the minimum over ordinary traces with
\(D'=4\ell-t_\ell^2>0\) and \(-D'\) nonsquare modulo \(p\).
Indeed ordinary Frobenius then commutes and supplies its generated
order. The supersingular and special fibres require the marked checks
in the hypothesis.
\end{itemize}

Put \(s=g/u-\lambda,\ s'=s-\tau g/u\), both positive. For integral
\(j\), \(h^\dagger\le160+c+uS\), since \(H>160\) implies
\(d>152\). Otherwise let \(L_0=p\log\ell_0\) where \(\ell_0\) is
a lower bound for the first possible pole prime. Substitution of
\eqref{eq:upper-height} gives the following upper bounds on
\(P-E_0-\epsilon\) in the three cases.
\[
 \lambda(160+c),\qquad
 228\lambda+206s-s'L_0,\qquad
 (220.2+c)\lambda+(220.2-28)s-s'L_0 .
\]
The last two expressions apply for \(d\le28\) and \(d>28\),
respectively. They use \(H\ge L+d\) and \(h^\dagger-H\le22\),
improved to \(c\) when \(|j|\ge1728(e^d-1)>e^{22}\).
At 331 one may simply use \((220.2+22)\lambda-s(L_0-220.2)\)
in both nonintegral cases. At 293 eliminate \(S\) directly using
\(L\le H\), giving \(\lambda(220.2/(1-\tau)+c)\) for all cases.

\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
\(p\)&\(w(p)\)&\(\ell_0\)&limiting \(D\)&lower bound for \(P\)&upper bound for \(P\)\\
\midrule
293&.4308313&587&3&1045.310&850.963\\
307&.2654810&613&28&753.501&744.355\\
311&.2197491&1867&163&703.804&694.299\\
313&.1971188&1877&67&693.255&676.350\\
317&.1523146&1901&163&719.428&639.719\\
331&0&661&163&588.080&571.750\\
\bottomrule
\end{tabular}
\end{center}
The upper bounds include the loss \(\epsilon\). For example, at
331 one can round \(E_0,\lambda,\epsilon\) up to \(61,3.047,.51\).
Each row gives a strict contradiction.

\subsection{Five comparisons without marked tables}

For \(337\le p\le359\) fix the integrality branch first. Use
\cite[(11.9) and (12.3)]{Wang} at the indicated width with \(s=1\)
in Wang's notation. Write \(g=6(J_1\sqrt{A/2}-1)\),
\(\mathcal B=\sum_{\ell<p}b_\ell\log\ell\) with the small-prime
minimum of Section~11.5, retaining the omission at 5. Thus
\[
 \mathcal B+gS\le E_0-11.8\log p+\lambda h^\dagger .
\]
Here \(B>2400\), \(256e^{3\pi r/8}/(9\pi^2)<3.40\) and
\(12(p-3.40)/(p+1)>11.8\).
With \(D_*=12z(\eta\sqrt{B/2}-J_1-10^{-8})\) the check
\(D_*/3-b_\ell>1.4(g+6)\) for \(5\le\ell<p\)
prevents double counting the positive inertia contribution.

At 337 the norm one Cartan modulo sign has order \(169\).
The part of projective inertia at 2 or 3 inside this group is trivial,
since it also has order dividing 12 or 6. Thus projective inertia
injects into the quotient of order two. In the nontrivial case an
inertia element \(U\) reverses the mark, so one of Frobenius and
\(U\) times Frobenius commutes, of degree \(\ell\) and depth at least
\(1/2\). The trivial case uses the usual Frobenius comparison.
This removes the \(D_*/6\) alternative in the minimum at 2 and 3
only for 337.

Set \(X=\mathcal B-E_0+11.8\log p,\ \Delta=g/u-\lambda>0\)
and \(L_0=p\log(2p-1)\). Here \(\tau=0\). For integral \(j\)
one can replace 160 by \(155.531\), since for \(d<152\)
one has \(h^\dagger\le152+c\) directly. The three contradiction
margins, in the same order as above, are
\[
 X-\lambda(155.531+c),\quad X-228\lambda+\Delta(L_0-206),\quad
 X-(220.2+c)\lambda+\Delta(L_0+28-220.2).
\]
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
\(p\)&\(r_{\rm int}\)&\(r_{\rm nonint}\)&integral&\(d\le28\)&\(d>28\)\\
\midrule
337&.102&.138&11.985&.794&3.972\\
347&.100&.120&3.979&42.812&45.755\\
349&.100&.120&5.363&62.343&65.395\\
353&.100&.120&8.133&101.985&105.255\\
359&.100&.120&12.287&162.887&166.481\\
\bottomrule
\end{tabular}
\end{center}
These are lower bounds from separate finite evaluations. In particular
the integral and nonintegral widths never contribute to the same
inequality. The interval checks certify these comparisons conditional
on Hypothesis~\ref{hyp:upper-transfer}. They do not independently
verify the geometric specialization, all torsion products, or Wang's
general spectral and intersection arguments.

\section{Scope of the reduction}

\begin{theorem}[Conditional assembly]\label{thm:conditional}
Suppose that the following inputs hold for non-CM elliptic curves
over \(\mathbb Q\) with image in a non-split Cartan normalizer.
\begin{enumerate}
\item At \(41\le p\le211\), assume the localization and height
hypotheses of Section~\ref{sec:discs}, including the stated
component corrections and level-specific integral constraints.
Assume that the terminal arrays in the accompanying calculation are
the resulting reductions of the equations.
\item At \(223\le p\le283\), assume
Hypotheses~\ref{hyp:middle-diagonal} and~\ref{hyp:middle-cover},
the validity of the finite marked lower bounds \(L_*\) and the
enclosures for the constants of Section~\ref{sec:middle}.
\item At \(293\le p<367\), assume
Hypothesis~\ref{hyp:upper-transfer} and the finite local and
numerical inputs of Section~\ref{sec:upper-fixed}.
\end{enumerate}
Then \(\bar\rho_{E,p}\) is surjective for every non-CM
\(E/\mathbb Q\) and every prime \(37<p<367\).
If the descent proposition of \cite[Section~12]{Wang} also holds,
the same conclusion holds for every prime \(p>37\).
\end{theorem}
\begin{proof}
At the first 35 primes the local obstructions give
Corollary~\ref{cor:low-discs}. At the next 14,
Proposition~\ref{prop:middle} gives a contradiction in each
height range. The last eleven are covered by the two comparisons
in Section~\ref{sec:upper-fixed}. Trial division gives all primes
in the interval by these three lists. For the additional assertion
apply Proposition~\ref{prop:upper-twist}. In each case use the
image dichotomy of \cite[Theorem~1.5]{FL}.
\end{proof}

\paragraph{Limits of verification.}
The checks on the arrays begin after the construction of the
rational-point equations or the specialization of the height
bounds. The most significant remaining tasks are to identify
the marked reductions and component corrections in every disc,
to certify the rank and height inputs in the exceptional cases,
and to justify the modified diagonal estimates uniformly in the
finite ranges actually used. In particular the spectral input
\cite[Section~10]{Spectral} concerns the height comparison.
By itself it provides neither the required local intersections
nor the estimates for the modified weights. An independent
verification at a formal endpoint of another theorem would not
settle these questions.

\paragraph{Computational material.}
The accompanying extract is organized as
\texttt{replay/sixty} in the
\href{https://github.com/huiminZheng-collab/serre-uniformity-cartan}{project repository}.
The unit calculation uses modular arithmetic. The terminal tests
take arrays of residues as input. The middle comparisons use
rational endpoints for the supplied intervals, with the upper
endpoint for a cost and the lower endpoint for a saving.
The extract does not regenerate all torsion rows or the analytic
height data. The source of a numerical input and the consequence
drawn from it must be checked separately.

\paragraph{Authorship and AI disclosure.}
Huimin Zheng initiated and directed this investigation.
OpenAI Codex and its subagents developed arguments, wrote and ran
programs, checked calculations and drafted the English text.
The computational work also draws on project contributions made
using Gemini, Kimi, DeepSeek and WorkBuddy.
The manuscript and the mathematical analysis were generated
primarily by AI. No independent human verification of the full
argument or formal verification of the reduction is claimed.

\end{document}